\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Smooth proper categories with arbitrary singularities, constant derived characters and fixed motives},pdfauthor={Eren Ercan},bookmarksnumbered=true}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newtheorem{remark}[theorem]{Remark}

\title[Arbitrary categorical singularities and fixed invariants]{Smooth proper categories with arbitrary singularities,\\
constant derived characters and fixed motives}
\author{Eren Ercan}
\date{26 November 2026}
\begin{document}
\begin{abstract}
Every singularity type of finite type over $\mathbb Z$ occurs in
the full unmarked formal deformation theory of a smooth proper
category with a full strong exceptional collection.  The realizing
categories are perfect categories of finite-dimensional split basic
directed algebras of global dimension at most three.  Three is the
optimal bound: split algebras of global dimension at most two have
unobstructed associative and categorical deformations, including
mixed-characteristic deformations.

On the entire realizing family, and on every formal deformation,
the universal additive and localizing motives are fixed sums of
copies of the coefficient-base motive.  This fixes integral
nonconnective K-theory, the derived Hochschild mixed complex and
the complete cyclotomic spectrum, including their trace maps.
The entire derived affine character algebra is a fixed discrete
product of copies of the coefficient ring, simultaneously in
every matrix size and every characteristic.  This includes
derived invariants of the full representation quotient stack
over arbitrary mixed-characteristic rings.
All comparisons hold over the whole coefficient ring and survive
arbitrary coefficient changes.

For each prime $p$ and integer $m\ge1$, we construct such a
category over a finite field $k/\mathbb F_p$ which has a deformation
over a local Artinian ring $R$ with residue field $k$ exactly when
$p^mR=0$.  Arbitrary ramified rings and all smooth proper DG or
Morita lifts are included.  An explicit $75$-dimensional algebra
over $\mathbb F_2$ has $HH^1=HH^2=0$, $HH^3=\mathbb F_2$, and
admits no deformation over any $R$ with $2R\ne0$.

The proof constructs an actual etale chart of the full associative-law
scheme from complete point--line incidence equations.  Its regular
generator lifts uniquely through every categorical deformation,
which identifies the entire categorical formal base with the
anchored incidence scheme.  A four-level projective bimodule
resolution supplies relative smoothness and all invariant comparisons.
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{Introduction}

The full deformation theory of a smooth proper category can have
every algebraic singularity while all its additive invariants remain
fixed.  This occurs among categories with full strong exceptional
collections, represented by finite-dimensional algebras of global
dimension three.  It persists over the integers: the same construction
prescribes exactly which nilpotent characteristics admit a lift.

We use small, pretriangulated, idempotent-complete linear DG categories,
taken up to derived Morita equivalence.  A category is proper over
a commutative ring $B$ when its morphism complexes are perfect
$B$-complexes, and it is smooth when its diagonal bimodule is perfect.
A relative strong exceptional collection $(P_1,\ldots,P_v)$ has
$\operatorname{RHom}(P_i,P_i)=B$, vanishing reverse Hom complexes,
and all its Hom complexes concentrated in degree zero.  It is full
when its terms generate the perfect category.  In the construction
below every Hom module in this collection is finite free over $B$.

Let $\operatorname{Alg}_D$ be the affine scheme over $\mathbb Z$
of all unital associative laws on a free module of rank $D$.
No decomposition or grading is marked.  Singularity types are
equivalence classes of pointed schemes under smooth morphisms.
For a finite-dimensional algebra $A/k$, its deformation problem
includes every finite free unital multiplication over a local
Artinian coefficient ring with identified special fibre $A$.
The categorical problem includes every smooth proper DG or Morita
deformation with that identified special fibre.

\begin{maintheorem}\label{main:directed-categorical-universality}
Every singularity type of finite type over $\mathbb Z$ occurs
simultaneously in a full associative-law scheme and in the full
formal deformation problem of a smooth proper category
$\operatorname{Perf}(A)$.  The algebra $A$ is split basic and
directed, has global dimension at most three and radical fourth
power zero, and satisfies
\[
                     Z(A)=k,\qquad HH^1(A,A)=0.
\]
Its projective modules form a full strong exceptional collection;
every simple module is individually exceptional.

There is an anchored incidence scheme $X$ and an actual unmarked
etale chart of $\operatorname{Alg}_D$ which is locally an open
subset of
\[
                       X\times\mathbb A^{D^2-D+1}.
\]
The isomorphism-class associative and categorical formal deformation
functors are both the functor of lifts of the point in $X$.
In particular this identifies their complete formal bases.

For every coefficient ring $B$ on the entire realizing family,
the algebra $A_B$ is relatively smooth and proper with a
projective diagonal resolution of length at most three, and
\[
 \mathcal U_{\mathrm{add}}(\operatorname{Perf}(A_B))
    \simeq\mathcal U_{\mathrm{add}}(\operatorname{Perf}(B))^{\oplus v},
 \qquad
 \mathcal U_{\mathrm{loc}}(\operatorname{Perf}(A_B))
    \simeq\mathcal U_{\mathrm{loc}}(\operatorname{Perf}(B))^{\oplus v}.
\]
These equivalences hold on every formal deformation and commute
with every coefficient change.
\end{maintheorem}

Here $\mathcal U_{\mathrm{add}}$ and $\mathcal U_{\mathrm{loc}}$
denote the universal additive and localizing invariants of perfect
categories.  The projective collection gives their displayed
decompositions by split exact sequences.  This uses the usual
additivity theory\,\cite{BlumbergGepnerTabuada2013}; it applies
simultaneously to every such invariant, over singular, nonreduced
and mixed-characteristic bases.  In particular it gives equivalences
\[
 K(A_B)\simeq K(B)^{\oplus v},\qquad
 C(A_B)\simeq C(B)^{\oplus v},\qquad
 \operatorname{THH}(A_B)\simeq\operatorname{THH}(B)^{\oplus v},
\]
where $K$ is integral nonconnective algebraic K-theory, $C$ is
the derived absolute Hochschild mixed complex, and the last
equivalence is an equivalence of cyclotomic spectra.
The mixed and cyclotomic comparisons use
\cite{Keller1998,BlumbergMandell2012}.  They retain cyclic,
negative cyclic and periodic cyclic homology, $TC,TC^{-},TP$,
Frobenius maps and the natural trace diagrams.  Each comparison
is over the same coefficient base.

\begin{maintheorem}\label{main:directed-arithmetic-obstructions}
For every prime $p$ and $m\ge1$, there is a finite field
$k/\mathbb F_p$ and a category as in Theorem~\ref{main:directed-categorical-universality}
which has a deformation over a local Artinian ring $R$ with
identified residue field $k$ if and only if $p^mR=0$.
Thus it lifts to $W(k)/p^m$ and has no lift to any coefficient
ring in which $p^m$ survives, including ramified rings.
The conclusion allows arbitrary associative laws and arbitrary
smooth proper DG or Morita deformations.

In every characteristic and for every $m\ge2$, the same class
of algebras also contains a finite free deformation over
$k[t]/(t^m)$ with nonzero first-order class in $HH^2(A,A)$ and
no lift over $k[t]/(t^{m+1})$.  All the invariant comparisons
of Theorem~\ref{main:directed-categorical-universality} hold
over the entire obstructed coefficient ring.

For split finite-dimensional algebras, global dimension at most
two gives unobstructed associative and categorical deformations
across every small Artinian extension, in arbitrary and mixed
characteristic.  The global-dimension bound three is therefore
optimal for the stated universality and obstructions.
\end{maintheorem}

The explicit arithmetic example in
Section~\ref{sec:fano-rigid-category} has dimension $75$ over
$\mathbb F_2$, has $16$ simple modules and satisfies
\[
 HH^0(A,A)=HH^3(A,A)=\mathbb F_2,
 \qquad HH^1(A,A)=HH^2(A,A)=0.
\]
It has only the trivial equicharacteristic deformation, while
every mixed-characteristic coefficient ring with $2\ne0$ is
excluded.  Its entire relative Hochschild complex has dimensions
$16,79,126,63$.  One integer associator coefficient, equal to
$-2$ with the convention $(ab)c-a(bc)$, represents the nonzero
arithmetic obstruction after division by two and reduction.

The representation comparison also holds in every dimension,
including its full derived invariant structure.  Here the derived
affine character algebra means derived global functions on the
quotient of the entire derived representation scheme.

\begin{maintheorem}\label{main:integral-derived-characters}
Let $A_B$ be any of the directed realizing algebras over an
arbitrary commutative coefficient ring $B$, with $v$ diagonal
idempotents.  For every $r\ge1$, restriction and inflation induce
equivalences of commutative derived algebras
\[
 R\Gamma\bigl([\mathbf{Rep}_{r,B}(A_B)/\mathrm{GL}_{r,B}],
                    \mathcal O\bigr)
   \simeq
 \prod_{\substack{d_1+\cdots+d_v=r\\d_i\ge0}}B.
\]
The ordinary affine character scheme is the corresponding finite
disjoint union of copies of $\operatorname{Spec}B$.  Both comparisons
hold over the entire realizing family and on every formal deformation,
commute with all coefficient changes, and identify direct sum with
addition of rank vectors.  In particular they hold on the actual
obstructed equal-characteristic and mixed-characteristic bases of
Theorem~\ref{main:directed-arithmetic-obstructions}.
\end{maintheorem}

The ordinary comparison follows from the inner torus action on the
full representation scheme; Section~\ref{sec:directed-affine-characters}
proves it directly over every ring.  For the derived comparison,
Section~\ref{sec:integral-derived-characters} retains every level of
a free simplicial associative resolution and all its matrix
coordinates.  On each rank component, a central block cocharacter
assigns positive weights to every generator.  Passing through the
full flag bundle replaces the block group by a Borel subgroup
without changing derived global functions.  Exact torus-weight
projection then removes every nonconstant term of its entire
unipotent cobar construction.  The calculation uses integral
characters of a torus, so it is valid even when a weight is divisible
by the residue characteristic.  The full framed derived schemes
and quotient stacks can still retain extension data.

Section~\ref{sec:directed-derived-characters} also gives a finite
relative bar--cobar DG model over coefficient $\mathbb Q$-algebras.
That explicit model is retained alongside the integral simplicial
proof.  The ordinary and relative derived representation functors
are due to Berest, Khachatryan and Ramadoss
\cite{BerestKhachatryanRamadoss2013}; equivariant relative DG
models and partial character constructions are developed by
D'Alesio \cite{DAlesio2022}.  The integral invariant calculation
above applies to the full directed families used here.

\subsection{Construction and previous results}

Lee and Vakil prove scheme-theoretic Mn\"ev--Sturmfels universality
for labelled incidences of points and lines in $\mathbb P^2$
over the integers\,\cite{LeeVakil2013}.  We encode that complete
incidence scheme as a module scheme for the incidence algebra of
a three-level poset, then take one one-point extension.  This
adds a fourth level and gives the global-dimension bound three.
An explicit normalization of every idempotent, Peirce corner and
composition constant gives the full unmarked etale chart.
The four projective anchor points remove all module automorphisms
except scalars, which makes the anchored incidence scheme the
entire isomorphism-class formal base.

Jelisiejew's universality theorem for Hilbert schemes of points
gives arbitrary singularities up to retraction and produces finite
commutative schemes with prescribed Witt lifting obstructions
\cite[Theorem~1.3 and the following discussion]{Jelisiejew2020}.
The present construction realizes exact full associative and
categorical deformation types in finite global dimension three,
with full strong exceptional collections and fixed universal
additive and localizing motives.  The arithmetic obstruction
phenomenon has the cited precedent; the smooth proper categorical
and homological restrictions are part of the simultaneous conclusion
here.

The regular generator transfers the full categorical deformation
problem to ordinary associative products.  Its self-Ext groups
in degrees one and two vanish, so the object obstruction theory
of To\"en and Vaqui\'e\,\cite{ToenVaquie2007} lifts it uniquely.
Properness and derived Nakayama make its lifted endomorphism
complex a finite free ordinary algebra.  This is why the
obstructions survive arbitrary DG or Morita lifts.  The proof
works over Artinian rings without a characteristic hypothesis.

The sharp lower bound uses the ordinary Hochschild obstruction
theory of associative products\,\cite{Gerstenhaber1964}.
For a split algebra, global dimension at most two bounds the
projective dimension of its diagonal by two.  Its third Hochschild
cohomology with every bimodule vanishes, so every small-extension
associator has a correcting two-cochain.  The argument also works
over mixed-characteristic coefficient rings.

\subsection{Conventions}

All algebras are unital, and all representation maps preserve
the unit.  Absolute Hochschild and cyclic constructions are derived
over $\mathbb Z$; relative versions may be taken over any common
ground ring.  An algebra is split basic over $k$ when its
semisimple quotient is a product of copies of $k$.  In a directed
algebra, ordered primitive idempotents satisfy
$e_jAe_i=0$ for $i>j$ and $e_iAe_i=k e_i$.
The labels in the construction specify a convenient family;
the associative and categorical deformation problems themselves
are unmarked.  Comparisons of their isomorphism-class functors
retain their formal bases, while the underlying groupoids continue
to have their unit automorphisms.

\section{Arbitrary associative deformation singularities in global dimension three}
\label{sec:directed-associative-universality}

We use unital associative algebras.  For a free module $W$ of rank $D$,
let $\operatorname{Alg}_D$ be the affine scheme over $\mathbb Z$ of
pairs $(\mu,1)$ satisfying the complete associativity and unit identities
on $W$.  Thus no idempotents, grading, quiver or filtration are marked
in this scheme.  Singularity types are taken up to the equivalence
generated by smooth morphisms of pointed schemes.

\begin{theorem}\label{thm:directed-associative-murphy}
Every singularity type of finite type over $\mathbb Z$ occurs in some
$\operatorname{Alg}_D$.  The realizing algebras have the following
simultaneous properties over their residue fields:
\begin{enumerate}
\item they are split basic directed algebras, their radical has fourth
power zero, and their global dimension is at most three;
\item their centre is the ground field and every derivation is inner;
\item their perfect derived category has a full strong exceptional
collection of projective modules, and every simple module is exceptional.
\end{enumerate}
The construction is defined over $\mathbb Z$.  Its entire realizing
family is finite free, smooth and proper over every coefficient base,
with a projective bimodule resolution of length at most three.

More precisely, let $X$ be a pointed incidence scheme supplied by
scheme-theoretic Mn\"ev universality.  There is an actual unmarked
etale chart on $\operatorname{Alg}_D$ whose source is, locally,
an open subset of $X\times\mathbb A^{D^2-D+1}$.
In particular, over a field $k$ and at the corresponding $k$-points,
\[
 \widehat{\mathcal O}_{\operatorname{Alg}_{D,k},A}
 \simeq
 \widehat{\mathcal O}_{X_k,x}
       [[z_1,\ldots,z_{D^2-D+1}]].
\]
\end{theorem}

The bound three is optimal for arbitrary deformation singularities:
Proposition~\ref{prop:global-dimension-two-unobstructed} below proves
that split finite-dimensional algebras of global dimension at most two
have unobstructed associative deformations, including across small
mixed-characteristic extensions.

\subsection{The complete incidence module}

Use the scheme-theoretic Mn\"ev--Sturmfels theorem
\cite[Theorem~1.2]{LeeVakil2013}.  Its incidence schemes parametrize
$m$ labelled points and $n$ labelled lines in $\mathbb P^2$, with a
specified incidence or nonincidence for every pair.  Distinctness
conditions are open.  The first four points are fixed to
\[
 [0,0,1],\quad[0,1,0],\quad[1,0,0],\quad[1,1,1].
\]
The theorem includes arbitrary nonreduced schemes and all characteristics.

Let $\mathcal I$ be the set of required point--line incidences and
write $c=|\mathcal I|$.  Form the poset $P$ consisting of the points,
the lines and a greatest element $\infty$, with
\[
 p<\ell\quad\Longleftrightarrow\quad(p,\ell)\in\mathcal I,
 \qquad p<\infty,\quad\ell<\infty.
\]
Let $\Lambda=\mathbb ZP$ be its incidence algebra, with basis
$e_{yx}$ for $x\leq y$ and product
$e_{zy}e_{yx}=e_{zx}$.  A left $\Lambda$-module with fixed free
vertex spaces
\[
 M_p=B,\qquad M_\ell=B^2,\qquad M_\infty=B^3
\]
over a commutative ring $B$ is given by all the matrices
\[
 u_p:B\longrightarrow B^3,\qquad
 L_\ell:B^2\longrightarrow B^3,\qquad
 v_{p\ell}:B\longrightarrow B^2
       \quad((p,\ell)\in\mathcal I),
\]
subject to the entire coefficient ideal
\begin{equation}\label{eq:complete-incidence-module}
             L_\ell v_{p\ell}=u_p
                    \qquad((p,\ell)\in\mathcal I).
\end{equation}
Denote this affine module scheme by $\mathcal R$.
It has $3m+6n+2c$ matrix coordinates and the displayed $3c$
coefficient equations; dependencies among them are retained.

Restrict to the open where the $u_p$ and $L_\ell$ are split
injections, all required nonincidences hold, the points and lines
are distinct, and the first four point images form a projective
frame.  A nonincidence is the invertibility of
$\det[u_p\mid L_\ell]$; the other conditions are the usual
nonvanishing minors.  Over every coefficient ring, the images
are then line and plane subbundles of $B^3$.  Equation
\eqref{eq:complete-incidence-module} says precisely that the point
subbundle is contained in the line subbundle.  Its factorization
through $L_\ell$ is unique.

Consequently this open $\mathcal R^\circ$ is a principal
$\mathrm{GL}_1^m\times\mathrm{GL}_2^n$ frame bundle over the
unanchored incidence scheme.  The four-point projective frame
identifies that latter scheme with $\mathrm{PGL}_3\times X$.
These are identities of functors on rings, including nonreduced
rings.  Locally on the standard minor charts,
$\mathcal R^\circ$ is therefore an open subset of
\begin{equation}\label{eq:module-incidence-frame-dimension}
               X\times\mathbb A^{m+4n+8}.
\end{equation}
All these maps and frame charts are defined over $\mathbb Z$.

\subsection{Removing the associative markings}

For the universal module $M$ on $\mathcal R$, form the triangular
one-point extension
\begin{equation}\label{eq:triangular-incidence-algebra}
 A(M)=
 \begin{pmatrix}
 B&0\\ M&\Lambda_B
 \end{pmatrix}.
\end{equation}
The new vertex, denoted $*$, precedes every vertex of $P$.
The off-diagonal corner $e_iA e_*$ is $M_i$.
The opposite corners are zero, and every diagonal corner is
generated by its idempotent.  The rank and vertex count are
\[
 D=c+3m+4n+5,\qquad v=m+n+2.
\]
There are four levels: $*$, points, lines and $\infty$.

\begin{lemma}\label{lem:unmarked-directed-associative-chart}
At every point of the preceding open family, the full scheme
$\operatorname{Alg}_D$ has an etale chart whose source is locally
an open subset of $X\times\mathbb A^{D^2-D+1}$.
The chart retains all associative-law directions.
\end{lemma}

\begin{proof}
First fix the standard complete orthogonal idempotents and all
their Peirce spaces in $W$.  Products of noncomposable corners
are then zero.  The one-dimensional $P$-corners can multiply
only along a chain $p<\ell<\infty$; write
\[
 e_{\infty\ell}e_{\ell p}
                   =a_{p\ell}e_{\infty p}.
\]
On the open $a_{p\ell}\ne0$, replace $e_{\ell p}$ by
$a_{p\ell}^{-1}e_{\ell p}$.  This makes the whole $P$-corner
exactly $\Lambda_B$.  There are no further nontrivial products
of three strict $P$-corners.  The remaining associativity equations
are exactly the module equations
\eqref{eq:complete-incidence-module}.  Thus the complete
fixed-Peirce coefficient scheme on this open is
\begin{equation}\label{eq:fixed-peirce-exact-source}
                  (\mathbb G_m)^c\times\mathcal R.
\end{equation}
This normalization is an invertible change of coordinates over
the localized coefficient ring, so it retains the coefficient
ideal scheme-theoretically.

Now allow every marking to vary.  Consider the incidence scheme
of an associative law, a complete labelled orthogonal idempotent
set, and a basis of every off-diagonal Peirce space.  Restrict to
the locus where the Peirce ranks are those above.  Its map to
$\operatorname{Alg}_D$ is smooth: complete orthogonal idempotents
lift across every nilpotent extension of rings, and, once lifted,
their corners are projective direct summands whose frames lift
across every square-zero extension.  Both the equations and the
frame conditions are of finite presentation.  This proves
smoothness by the infinitesimal criterion over $\mathbb Z$ itself.

With the complete chosen basis, this incidence scheme is
$\mathrm{GL}_D$ times the fixed-Peirce coefficient scheme.
Write
\[
 q=\sum_{i\ne j}(\operatorname{rank}e_iAe_j)^2
       =c+2m+5n+9.
\]
The relative fibre dimension of the smooth forgetful map is
\begin{equation}\label{eq:directed-marking-fibre-dimension}
             f=D-v+q=2c+4m+8n+12.
\end{equation}
Indeed, nearby complete idempotent systems are conjugate by
units.  Their stabilizer is the product of the diagonal unit
groups, so that their smooth parameter space has dimension
$D-v$.  Once they are chosen, the off-diagonal frames have
dimension $q$.

For completeness, one can remove these smooth directions by an
actual etale slice.  At the selected point, the tangent vectors
in a fibre project injectively to the $\mathrm{GL}_D$ matrix
directions.  Idempotent conjugations are the changes
$\operatorname{ad}(a)$ with $a$ in the sum of strict corners,
of dimension $D-v$.  Their projection is injective because a
strict-corner element commuting with every idempotent is zero.
The remaining frame changes preserve every idempotent and form
the direct sum of the endomorphism spaces of the strict corners,
of dimension $q$.  These two matrix subspaces intersect trivially:
the former is detected on the idempotents, and the latter
annihilates them.  Their accompanying coefficient variations
are determined by change of basis.

Choose $f$ matrix coordinates whose differentials restrict to a
basis on this fibre tangent space, and set them equal to their
values at the identity matrix.  The resulting transverse slice
of the smooth map is etale near the point.  The coordinates may
be chosen from ordinary matrix entries, so this construction is
valid in every characteristic.  Its matrix dimension is $D^2-f$.
Combining \eqref{eq:fixed-peirce-exact-source} with
\eqref{eq:module-incidence-frame-dimension} gives the remaining
smooth dimension
\[
 (D^2-f)+c+(m+4n+8)=D^2-D+1.
\]
This is the asserted unmarked etale chart.
\end{proof}

\subsection{Relative smoothness, exceptional collections and rigidity}

\begin{lemma}\label{lem:directed-length-three-resolution}
Let $B$ be any commutative ring and let $A_B$ be a member of the
preceding family.  Put $S=\bigoplus_i Be_i$ and let $J$ be the
sum of its strict corners.  The normalized $S$-relative bar
complex
\begin{equation}\label{eq:finite-relative-bimodule-bar}
 0\longrightarrow A\otimes_S J^{\otimes_S3}\otimes_S A
 \longrightarrow\cdots\longrightarrow
 A\otimes_S J\otimes_S A
 \longrightarrow A\otimes_S A
 \longrightarrow A\longrightarrow0
\end{equation}
is a projective $A\otimes_B A^{\mathrm{op}}$-resolution.  It is
finite and commutes with every coefficient change.  In particular
$A_B$ is smooth and proper over $B$; over a field its global
dimension is at most three.
\end{lemma}

\begin{proof}
Every tensor of $q$ strict corners follows a strictly increasing
chain of $q$ vertices.  There are only four levels, so
$J^{\otimes_S4}=0$ and also $J^4=0$.  The normalized relative
bar resolution has the ordinary bar differential and is exact:
its augmented unnormalized version is contracted by insertion
of the unit, and the usual degeneracy splitting removes the
copies of $S$.  This proof is integral and split on the underlying
$B$-modules.

Each remaining term is a finite direct sum of modules
$Ae_i\otimes_B e_jA$, with multiplicities given by tensor products
of free corner modules.  Such a bimodule is a direct summand of
$A\otimes_B A^{\mathrm{op}}$.  Thus every term is projective,
and the displayed resolution proves smoothness.  The underlying
$B$-module $A$ is finite free, which proves properness.
Over a field, tensor the resolution with an arbitrary left
$A$-module.  It remains exact because it is split as a complex
of right $A$-modules, and every resulting term is a direct sum
of projective left modules $Ae_i$.  This proves the global
dimension bound.  All formulas use only the complete corner
multiplication and survive every base change.
\end{proof}

Order the vertices by their four levels.  The right projective
modules $P_i=e_iA$ satisfy
\[
 \operatorname{RHom}_A(P_i,P_j)=e_jAe_i,
\]
which is finite free over $B$ and concentrated in degree zero.
The diagonal is $B$ and the reverse corners vanish.  Their
direct sum is the regular module.  They therefore form a full
relative strong exceptional collection, giving a split
semiorthogonal decomposition with one copy of
$\operatorname{Perf}(B)$ for each vertex.

Over a field the simple modules are precisely the vertex
modules $S_i$.  Applying the same relative bar resolution to
$S_i$ and then taking $\operatorname{Hom}_A(-,S_i)$ leaves only
degree zero: a positive-length strict chain cannot start and
end at $i$.  Thus
\[
             \operatorname{RHom}_A(S_i,S_i)\simeq k.
\]
The same assertion gives $B$ for the corresponding vertex-module
family over an arbitrary coefficient base.  Cross-vertex
extensions are retained; the simple collection is exceptional
and need not be strong.

\begin{lemma}\label{lem:directed-centre-outer-derivations}
On the entire incidence open, $Z(A_B)=B$ and
$\operatorname{Der}_B(A_B)=\operatorname{Inn}_B(A_B)$.
These identities hold after every coefficient change.
\end{lemma}

\begin{proof}
An endomorphism of $M$ is determined by its map on $B^3$ because
all maps into $M_\infty$ are injections.  This endomorphism
preserves the four anchor lines.  Preservation of the first
three makes its matrix diagonal, and preservation of the fourth
makes all three diagonal entries equal.  Hence
$\operatorname{End}_{\Lambda_B}(M)=B$, over nonreduced bases as
well.  The projective frame transports this calculation to the
unanchored open.

A derivation of $A_B$ can first be made zero on every idempotent
by subtracting an inner derivation; the usual formula follows
from differentiating $e_ie_j=\delta_{ij}e_i$ and
$\sum e_i=1$.  Its restriction to the $\Lambda$ corner scales
each one-dimensional arrow.  The derivation equation on
$e_{\infty\ell}e_{\ell p}=e_{\infty p}$ says that these
scalars are differences of vertex scalars.  Subtract the
corresponding diagonal inner derivation.  What remains vanishes
on $\Lambda_B$ and is a $\Lambda_B$-linear endomorphism of $M$.
It is scalar by the first paragraph and is removed by an inner
derivation using the new vertex idempotent.  This proves the
derivation assertion without a division.

An element of the centre must commute with the idempotents, so
it is diagonal.  Every strict corner forces equality of the
two corresponding diagonal scalars.  The new vertex is linked
to every old vertex by a nonzero free corner, so all scalars
are equal.  This proves the centre assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:directed-associative-murphy}]
Choose $X$ with the prescribed singularity type by the
scheme-theoretic incidence universality theorem.  Its module
frame scheme is nonempty over the point, and the one-point
extension gives the desired algebra.  Lemma
\ref{lem:unmarked-directed-associative-chart} proves the full
unmarked singularity assertion.  The other properties follow
from Lemmas~\ref{lem:directed-length-three-resolution} and
\ref{lem:directed-centre-outer-derivations} and the exceptional
collections just constructed.
\end{proof}

\subsection{The optimal global-dimension bound}

\begin{proposition}\label{prop:global-dimension-two-unobstructed}
Let $A$ be a finite-dimensional split algebra over a field $k$.
If its global dimension is at most two, then every unital
associative deformation of $A$ lifts across every small extension
of local Artinian coefficient rings with residue field $k$.
The coefficient rings may have mixed characteristic.
In particular the full associative-law scheme is smooth at
$A$, relatively to $\mathbb Z$ in the mixed-characteristic case.
\end{proposition}

\begin{proof}
For finite-dimensional left $A$-modules $V,W$, the ordinary bar
adjunction gives
\[
 \operatorname{Ext}_{A^e}^q
       (A,\operatorname{Hom}_k(V,W))
       \simeq \operatorname{Ext}_A^q(V,W).
\]
Because $A$ is split, every simple $A^e$-module is of the form
$\operatorname{Hom}_k(S_j,S_i)$ for simple $A$-modules.
The right side vanishes for $q>2$.  Projective dimension over
a finite-dimensional algebra is detected by Ext to its simple
modules, so $\operatorname{pd}_{A^e}A\leq2$.  Hence
$HH^3(A,N)=0$ for every $A$-bimodule $N$.

For a small extension $B'\to B$ with kernel $I$, lift all
structure constants of a deformation arbitrarily, retaining
the unit.  The associator of this lifted product lies in
$I\otimes_k A$ and is a normalized Hochschild three-cocycle
for $A$.  Its class is zero by the preceding vanishing.
Subtracting a normalized two-cochain with that coboundary
removes the associator, since $I^2=0$.  This argument does
not require an embedding of $k$ in $B'$ and therefore applies
to mixed characteristic.  The complete coefficient scheme
is of finite presentation, so the infinitesimal lifting
criterion gives the asserted smoothness.
\end{proof}

\subsection{All additive invariants on every coefficient base}

An additive invariant of perfect categories means a Morita-invariant
functor which sends a split exact sequence of small stable or DG
categories to a direct sum.  Every localizing invariant has this
property.  Write $\mathcal U_{\mathrm{add}}$ and
$\mathcal U_{\mathrm{loc}}$ for the corresponding universal motives.

\begin{theorem}\label{thm:directed-universal-additive-motive}
For every coefficient ring $B$ and every member $A_B$ of the
entire realizing family, its ordered projectives give
\[
 \mathcal U_{\mathrm{add}}(\operatorname{Perf}(A_B))
       \simeq \bigoplus_{i=1}^{v}
                    \mathcal U_{\mathrm{add}}(\operatorname{Perf}(B)),
\]
and the same equivalence for $\mathcal U_{\mathrm{loc}}$.
Thus every additive or localizing invariant is independent of
the incidence parameters over that same coefficient base.
The maps commute with all coefficient changes.

In particular this identifies the entire integral nonconnective
K-theory spectrum, the derived absolute Hochschild mixed complex, and
topological Hochschild homology as a cyclotomic spectrum with
the direct sum of $v$ copies of the corresponding invariant of
$B$.  It consequently identifies $HH,HC,HN,HP,TC,TC^{-},TP$ and
all their natural comparison maps and trace diagrams.
Here the absolute Hochschild and cyclic constructions use derived
tensor products over $\mathbb Z$; the same comparison holds relative
to any common ground ring.
\end{theorem}

\begin{proof}
The full strong exceptional projective collection supplies a
sequence of split exact categorical decompositions with terms
$\operatorname{Perf}(B)$.  The inclusion of each term is tensor
product with $P_i$, and its right adjoint is
$\operatorname{RHom}_A(P_i,-)$.  The vanishing reverse corners
and the fact that $\bigoplus_iP_i=A$ prove both semiorthogonality
and generation.  Applying any additive invariant gives the
displayed decomposition.  Every functor and adjunction is
defined by the finite free corner bimodules, so this argument
commutes with arbitrary coefficient changes.

Integral nonconnective K-theory and the derived mixed-complex functor
are localizing invariants.  Topological Hochschild homology is
additive with its natural cyclotomic structure.  Apply these
functors to the same split decompositions.  Taking the circle
or cyclic homotopy constructions preserves finite direct sums,
and trace naturality gives the stated diagram comparisons.
These are equivalences induced by the projective collection;
they impose no regularity or characteristic hypothesis on $B$.
\end{proof}

\subsection{Obstructions at every order and in every residue characteristic}

\begin{theorem}\label{thm:directed-delayed-associative-obstructions}
The following statements hold while preserving all properties
and invariant comparisons above.
\begin{enumerate}
\item For every field characteristic and every $m\geq2$, there
is a finite-dimensional algebra $A$ over an algebraically closed
field $k$ of that characteristic and a finite free deformation
$A_m$ over $k[t]/(t^m)$ with nonzero first-order class in
$HH^2(A,A)$ which has no flat associative lift to
$k[t]/(t^{m+1})$.
\item For every prime $p$ and every $m\geq1$, there is a finite
field $k/\mathbb F_p$ and a split finite-dimensional algebra
$A/k$ which has a finite free lift $A_m$ over $W(k)/p^m$ and
has no flat associative lift over $W(k)/p^{m+1}$.
\end{enumerate}
The nonliftability allows every associative multiplication and
every reduction isomorphism.  At every existing level, the
entire additive and localizing motive, including integral K-theory
and the full cyclotomic structure, is the fixed sum of copies of
that coefficient base.
\end{theorem}

\begin{proof}
For the first assertion choose a source with completed
local ring $k[[x,z_1,\ldots,z_s]]/(x^m)$, supplied up to smooth
variables by scheme-theoretic universality.  The full-law chart
has the same ring after adding further smooth variables.  The
map $x\mapsto t$, with all other variables zero, gives the
deformation over $k[t]/(t^m)$.  Any lift one order further would
send $x$ to $t+at^m$ and therefore $x^m$ to the nonzero element
$t^m$ in $k[t]/(t^{m+1})$.  A reduction isomorphism can be
lifted to a module frame, so allowing it does not change the
contradiction.

The nilpotent coordinate $x$ vanishes on the reduced formal
change-of-basis orbit, even after adjoining all smooth variables.
Its differential is nonzero on the chosen path.  That tangent
therefore lies outside the tangent to the reduced orbit, hence
outside the subspace of associative coboundaries.  Its
first-order Hochschild class is nonzero in every characteristic.

For the second statement choose the singularity type
$\operatorname{Spec}(\mathbb Z/p^m)$.  Its incidence realization
has a closed point with finite residue field $k/\mathbb F_p$.
Smoothness of the realizing source over this target gives
completed local ring
\[
                 W(k)/p^m[[z_1,\ldots,z_s]].
\]
The actual unmarked etale chart over $\mathbb Z$ gives the
same description for the associative-law completion after
adding smooth variables.  Setting these variables to zero
gives a lift over $W(k)/p^m$.  A lift to $W(k)/p^{m+1}$ would
contradict the equation $p^m=0$ in that completed law ring.
This again concerns every unmarked associative lift.

Both paths lie in the open directed construction.  Theorem
\ref{thm:directed-universal-additive-motive} applies over each
whole nonreduced coefficient ring and to every transition map.
\end{proof}

\section{The full deformation problem for smooth proper categories}
\label{sec:directed-categorical-deformations}

All coefficient rings in this section are commutative local Artinian
rings with a specified residue field $k$.  They may have mixed
characteristic.  A deformation includes an identification of its
special fibre.  A categorical deformation of $\operatorname{Perf}(A)$
means a smooth proper linear DG category, taken up to derived Morita
equivalence compatible with that identification.  No generator,
idempotents, exceptional collection or heart is included in this
deformation datum.

\begin{lemma}\label{lem:regular-generator-lifts-categorically}
Let $A$ be a finite-dimensional $k$-algebra which is smooth over $k$.
For every local Artinian coefficient ring $B$, the map
\[
 \begin{gathered}
 \{\text{finite free associative deformations of }A\text{ over }B\}/\simeq
 \\[-2pt]\big\downarrow\\[-2pt]
 \{\text{smooth proper categorical deformations of }
                       \operatorname{Perf}(A)\text{ over }B\}/\simeq
 \end{gathered}
\]
given by $A_B\mapsto\operatorname{Perf}(A_B)$ is a bijection.
It is natural in $B$.  In particular, an ordinary algebra deformation
lifts across an Artinian coefficient extension if and only if its
perfect category has a smooth proper DG or Morita lift.
\end{lemma}

\begin{proof}
We give the lifting argument, including the points which are needed
in mixed characteristic.  For a smooth proper DG category $\mathcal C$
over a commutative ring, the deformation complex of an object $E$ is
$\operatorname{RHom}_{\mathcal C}(E,E)[1]$.
Across a square-zero extension with kernel $I$, its obstruction lies in
$\operatorname{Ext}^2(E,E\otimes^{\mathbf L}I)$; if it vanishes, its
isomorphism classes of lifts form a torsor under
$\operatorname{Ext}^1(E,E\otimes^{\mathbf L}I)$.
This object obstruction theory holds over arbitrary commutative
base rings: the object moduli construction and its tangent complex
are \cite[Theorem~3.6, Corollaries~3.15 and~3.17]{ToenVaquie2007}.
In a projective DG-module presentation it is also the direct
curvature calculation: lift the graded module and its differential,
take the class of the square of the lifted differential in degree
two, and correct the differential by a degree-one map.
The calculation uses $I^2=0$ and no division.

Start with the regular right module $E=A$.  Its endomorphism complex
is the ordinary algebra $A$, in degree zero.  Inductively suppose
that its lift over an Artinian quotient $B$ has endomorphism algebra
$A_B$, finite free over $B$ and concentrated in degree zero.
For a further small extension $B'\to B$, both relevant positive
Ext groups vanish because
\[
 \operatorname{RHom}(E,E\otimes^{\mathbf L}_B I)
       \simeq A_B\otimes_B I
\]
is concentrated in degree zero.  Thus $E$ lifts, uniquely up to
isomorphism, to an object $E'$ of the categorical deformation over
$B'$.  Properness makes
$C'=\operatorname{RHom}(E',E')$ a perfect $B'$-complex.
Its derived reduction is the finite free module $A_B$ in degree
zero.  A bounded finite free complex over the local Artinian ring
$B'$ can be made minimal by splitting off invertible differential
entries.  Its reduction modulo the maximal ideal then has zero
differential.  Since that reduction is concentrated in degree zero,
all other free terms vanish.  Consequently $C'$ has cohomology only
in degree zero and
\[
                  A_{B'}=H^0(C')
\]
is finite free over $B'$.  The standard multiplicative truncation
gives quasi-isomorphisms $C'\leftarrow\tau_{\leq0}C'\to A_{B'}$.
In particular the endomorphism algebra is an ordinary associative
lift of $A_B$.

We also verify that $E'$ remains a generator.  A finite free algebra
over an Artinian ring whose special fibre is smooth is relatively
smooth.  One proof lifts a finite projective diagonal resolution of
the special fibre: lift the projective terms and the successive
surjections; their kernels are free over the coefficient ring.
When the reduced kernel is projective, lift its defining idempotent
and a surjection from the corresponding projective module.  Reduction
makes that surjection an isomorphism, and Nakayama's lemma makes it
an isomorphism before reduction.  This terminates the resolution.
Thus $A_{B'}$ has a finite projective relative diagonal resolution.
For any $X\in\mathcal C'$, properness makes
$\operatorname{RHom}(E',X)$ perfect over $B'$, and this diagonal
resolution makes it perfect over $A_{B'}$.  Hence the fully faithful
functor
\[
  \operatorname{Perf}(A_{B'})\longrightarrow\mathcal C',
               \qquad N\longmapsto N\otimes_{A_{B'}}^{\mathbf L}E'
\]
has the right adjoint $\operatorname{RHom}(E',-)$.  Its counit is an
isomorphism after reduction because the reduced regular module
generates.  The cone $Z$ therefore reduces to zero.  The perfect
complex $\operatorname{RHom}(Z,Z)$ has zero reduction, so derived
Nakayama gives $\operatorname{RHom}(Z,Z)=0$, and hence $Z=0$.
The functor is an equivalence.  This proves essential surjectivity
by induction through small extensions.  The same resolution argument
shows that every finite free algebra deformation on the left is
smooth and proper, as required to define the map.

Finally, suppose a Morita equivalence between two such categorical
deformations reduces to the specified identity equivalence on the
special fibre.  It sends the first regular generator to a lift of
the second regular generator.  The vanishing of the degree-one
object obstruction group, applied through small extensions, makes
these objects isomorphic.  Taking their endomorphism algebras gives
an ordinary algebra isomorphism.  Its reduction can be made the
specified identity by adjusting the object isomorphism with a lift
of a unit; units lift across nilpotent extensions.  This proves
injectivity.  Every construction respects reduction, which gives
the asserted naturality and the lifting equivalence.
\end{proof}

The assertion concerns isomorphism classes of deformations and their
versal bases.  Natural transformations between Morita equivalences
retain the usual unit automorphisms; these are not removed by
identifying the isomorphism-class deformation functors.

\begin{lemma}\label{lem:incidence-is-full-formal-base}
Let $x\in X(k)$ be an anchored incidence point, and let $A=A(x)$
be its one-point extension.  The functor of unmarked associative
deformations of $A$, up to isomorphisms inducing the identity on
the special fibre, is naturally isomorphic to the functor of
lifts of $x$ in $X$.  This holds for local Artinian coefficient
rings in arbitrary and mixed characteristic.
\end{lemma}

\begin{proof}
In any deformation of $A$, lift the special-fibre complete labelled
idempotent system.  Every two choices are conjugate by a unit
congruent to one.  Its Peirce modules are free, their ranks are
unchanged, and the opposite zero corners remain zero.  Choose
corner frames lifting the given special-fibre frames.  All
$P$-composition constants remain units.  The normalization in
Lemma~\ref{lem:unmarked-directed-associative-chart} therefore gives
exactly the fixed incidence algebra $\Lambda_B$ and a module $M_B$
satisfying every equation in
\eqref{eq:complete-incidence-module}.

Take the images of the maps $u_p$ and $L_\ell$ inside the rank-three
module $M_\infty$.  Their injectivity and every specified open
condition persist across the nilpotent base.  Changing a point or
line frame changes its parametrization and leaves its image
unchanged.  A change of basis of $M_\infty$ changes the entire
configuration by one projective transformation.  The four labelled
anchor points form a projective frame and uniquely normalize that
transformation, yielding a lift of $x$ in $X$.

This normalized incidence point does not depend on the remaining
choices.  Idempotent conjugation is an algebra isomorphism.  Two
normalizations of the incidence-algebra corner differ by an
automorphism fixing its labelled idempotents.  Such an automorphism
scales its one-dimensional corners by units $b_{yx}$ satisfying
$b_{zy}b_{yx}=b_{zx}$.  The greatest vertex gives
$b_{yx}=b_{\infty x}/b_{\infty y}$, so this automorphism is diagonal
inner conjugation and has the already accounted-for effect on
the module frames.  These operations exhaust the frame choices.

Conversely, any lift in $X$ admits point and line frames over the
local Artinian base.  They give a module and the displayed one-point
extension.  Two frame choices give isomorphic extensions, compatibly
with the special-fibre identification.  If two extensions are
isomorphic, first conjugate their lifted labelled idempotents to
match, then normalize their $\Lambda$ corners as above.  The
remaining isomorphism identifies their images in $M_\infty$ up to
a common projective transformation, and anchoring makes their
points of $X$ equal.  These two constructions are inverse and
commute with coefficient changes.
\end{proof}

\begin{theorem}\label{thm:smooth-proper-categorical-murphy}
Every singularity type of finite type over $\mathbb Z$ occurs as
a miniversal formal deformation type of a smooth proper category
with a full strong exceptional collection.  The realizing categories
are $\operatorname{Perf}(A)$ for finite-dimensional split basic
directed algebras of global dimension at most three, with radical
fourth power zero, centre $k$ and $HH^1(A,A)=0$.

For an incidence point $x$ with residue field $k$, the full unmarked
categorical deformation functor on isomorphism classes has formal
base $\widehat{\mathcal O}_{X,x}$, with the residue field identified.
For deformations over coefficient $k$-algebras at a $k$-valued
point, the corresponding base is
$\widehat{\mathcal O}_{X_k,x}$.
Every categorical deformation over an Artinian coefficient ring
has a full relative strong exceptional collection.  Its universal
additive and localizing motives are the fixed sum of the $v$
copies of the coefficient-base motive in
Theorem~\ref{thm:directed-universal-additive-motive}.
These conclusions include mixed characteristic.
\end{theorem}

\begin{proof}
Combine Lemmas~\ref{lem:regular-generator-lifts-categorically}
and~\ref{lem:incidence-is-full-formal-base}.  Every local Artinian
deformation is isomorphic, or Morita equivalent in the categorical
formulation, to the one-point extension of its corresponding
incidence module.  The four-level projective collection and its
finite diagonal resolution therefore apply throughout the entire
formal deformation problem.  Scheme-theoretic incidence
universality supplies every asserted formal singularity type.
\end{proof}

\begin{corollary}\label{cor:categorical-obstructions-and-witt}
The deformations in
Theorem~\ref{thm:directed-delayed-associative-obstructions}
have no smooth proper DG or Morita lift to the next coefficient
ring.  Thus obstructions of every prescribed order, and the stated
Witt lifting obstructions for every prime, occur in categories
with full strong exceptional collections while their entire
additive and localizing motives and their full cyclotomic
invariants remain fixed over every existing level.

More precisely, for every prime $p$ and $m\geq1$ there is such
a category over a finite field $k/\mathbb F_p$ which admits a
deformation over a local Artinian ring $R$ with identified
residue field $k$ if and only if $p^mR=0$.  This includes
all ramified coefficient rings.

For split finite-dimensional algebras, global dimension at most
two is unobstructed in this same categorical deformation problem.
Consequently three is the optimal global-dimension bound for
these arbitrary categorical deformation singularities.
\end{corollary}

\begin{proof}
An arbitrary categorical lift would lift its regular generator
and would give an ordinary algebra lift by
Lemma~\ref{lem:regular-generator-lifts-categorically}, contradicting
the full-law obstruction.  For the stronger arithmetic statement,
take the source $\operatorname{Spec}(\mathbb Z/p^m)$.  At a finite
closed residue field $k$ its smooth incidence cover has completed
local ring
\[
                    W(k)/p^m[[z_1,\ldots,z_s]].
\]
This is the actual categorical deformation base by
Lemma~\ref{lem:incidence-is-full-formal-base}.  A map to $R$ forces
$p^mR=0$.  Conversely, the identified finite residue field gives
a map $W(k)\to R$ by the formal etaleness of the unramified
Cohen ring over $\mathbb Z_p$.  When $p^mR=0$ this map factors
through $W(k)/p^m$, and sending every $z_i$ to zero gives the
deformation.  For global dimension at most two,
Proposition~\ref{prop:global-dimension-two-unobstructed} supplies
every algebra lift, and the same lemma identifies the categorical
deformation problem.  The invariant comparisons are those of the
same relative projective collections over the whole coefficient
rings, including their nilpotents.
\end{proof}

\section{An explicit rigid category in characteristic two}
\label{sec:fano-rigid-category}

The preceding arithmetic phenomenon already occurs in a
$75$-dimensional algebra whose structure constants are zero or one.
It gives a rigid category in characteristic two with a nonzero
mixed-characteristic obstruction.

Let $k=\mathbb F_2$.  In $k^3$ put
\[
 u_1=e_1,\quad u_2=e_2,\quad u_3=e_3,\quad
 u_4=(1,1,1),\quad u_5=(1,1,0),\quad
 u_6=(1,0,1),\quad u_7=(0,1,1).
\]
Take seven labelled lines with the following incidence triples:
\begin{equation}\label{eq:fano-incidence-triples}
 (1,2,5),\ (1,3,6),\ (2,3,7),\ (3,4,5),\
 (2,4,6),\ (1,4,7),\ (5,6,7).
\end{equation}
For a triple $(i,j,h)$ use $L_\ell=[u_i\mid u_j]$ and use
the incidence coordinates $(1,0),(0,1),(1,1)$, respectively.
Thus $L_\ell v_{p\ell}=u_p$ for all $21$ incidences over $k$.
These matrices completely specify the module $M$ and the
one-point extension $A$ in
\eqref{eq:triangular-incidence-algebra}.  Its multiplication
consists of the incidence-algebra products, these module maps,
the idempotent actions, and zero for every noncomposable pair.

\begin{proposition}\label{prop:explicit-fano-rigid-nonliftable}
The algebra $A$ just defined has dimension $75$, has $16$
one-dimensional simple modules, and has global dimension exactly
three.  Its Hochschild cohomology is
\[
 HH^0(A,A)=k,\qquad HH^1(A,A)=HH^2(A,A)=0,
 \qquad HH^3(A,A)=k,
\]
and it vanishes in degrees greater than three.
Its category $\operatorname{Perf}(A)$ has a full strong
exceptional collection of length $16$.

For every local Artinian ring $R$ with identified residue field
$\mathbb F_2$, the category has a smooth proper $R$-linear
deformation if and only if $2R=0$.  When it exists it is unique
up to Morita equivalence compatible with the special fibre,
and it is $\operatorname{Perf}(A\otimes_{\mathbb F_2}R)$.
The same uniqueness and existence statement holds for ordinary
associative deformations up to algebra isomorphism.

For every such coefficient ring of characteristic two,
\[
 \mathcal U_{\mathrm{add}}(A_R)
       \simeq\mathcal U_{\mathrm{add}}(R)^{\oplus16},
 \qquad
 \mathcal U_{\mathrm{loc}}(A_R)
       \simeq\mathcal U_{\mathrm{loc}}(R)^{\oplus16}.
\]
In particular integral K-theory, the derived mixed complex and
the full cyclotomic spectrum are the corresponding $16$ copies
of those of $R$.
\end{proposition}

\begin{proof}
Anchor the first four points to the vectors displayed above;
their order differs from the earlier convention by a coordinate
permutation.  The first and fourth lines force point $5$ to be
the intersection of $\langle e_1,e_2\rangle$ and
$\langle e_3,(1,1,1)\rangle$, hence to be $[1,1,0]$.
Likewise the second and fifth lines force $[1,0,1]$, and the
third and sixth force $[0,1,1]$.  These intersection calculations
use unit minors and hold over arbitrary coefficient rings.
Each of the first six lines is then determined by two of its
points.  The last line is determined by points $5$ and $6$;
its remaining incidence is exactly
\[
 \det[\,u_5\mid u_6\mid u_7\,]=-2=0.
\]
All required nonincidences and distinctness conditions have
unit minors after imposing $2=0$.  Therefore the entire
anchored incidence scheme on this frame chart is
$\operatorname{Spec}(\mathbb Z/2)$, scheme-theoretically.
Lemma~\ref{lem:incidence-is-full-formal-base} identifies this
with the full associative isomorphism-class deformation functor,
and Lemma~\ref{lem:regular-generator-lifts-categorically}
gives the categorical statement.  This proves both uniqueness
in characteristic two and nonexistence for every $R$ with
$2R\ne0$, including ramified rings.

Here $m=n=7$ and $c=21$, so $D=75$ and $v=16$.
The general results give $HH^0=k$, $HH^1=0$ and the
length-three diagonal resolution.  Since the equicharacteristic
formal deformation functor is a point, $HH^2=0$.
For an explicit dimension calculation, apply
$\operatorname{Hom}_{A^e}(-,A)$ to
\eqref{eq:finite-relative-bimodule-bar}.  The resulting
normalized relative Hochschild complex has term dimensions
\[
                16,\quad79,\quad126,\quad63.
\]
The first two dimensions count the diagonal and the squared
strict-corner ranks.  The degree-two dimension is
$2c+3m+6n+c=126$, counting the four possible types of
two-step strict chain, and the degree-three dimension is
$3c=63$, counting $*<p<\ell<\infty$.
Their alternating sum is zero.  Thus $HH^3=k$, and every
higher group vanishes.  The global dimension is at most three
by the diagonal resolution and is exactly three by
Proposition~\ref{prop:global-dimension-two-unobstructed}
and the established mixed-characteristic obstruction.
The exceptional collection and the motive comparisons are
the general projective construction.
\end{proof}

The obstruction has one explicit nonzero coefficient.  Keep the
displayed integer point and line vectors.  For lines four,
five and six, replace the third incidence coordinate by $(-1,1)$;
leave $(1,1)$ for the other four third incidences.  All module
identities then hold over $\mathbb Z$ except
\[
               L_7(1,1)-u_7=2e_1.
\]
Consequently the associator $a(bc)-(ab)c$ of this integer multiplication is
supported on the single strict chain
$*<p_7<\ell_7<\infty$, with value $2e_1$.
After division by two and reduction modulo two, this gives the
nonzero generator of $HH^3(A,A)$ obstructing a lift to
$\mathbb Z/4$.  Were its class zero, a normalized Hochschild
two-cochain correction would make the product associative over
$\mathbb Z/4$, contradicting the complete formal-base calculation.

\section{All matrix-size affine characters of directed algebras}
\label{sec:directed-affine-characters}

Let $B$ be a commutative ring.  Suppose a finite free unital
$B$-algebra $A$ has orthogonal idempotents $e_1,\ldots,e_v$
whose sum is one, with
\[
 e_iAe_i=Be_i,\qquad e_jAe_i=0\quad\text{unless }i\le j.
\]
Assume every corner is finite free over $B$.  Put
$S=\bigoplus_iBe_i$ and let $J$ be the sum of the strict
corners, so that $A=S\oplus J$ and $J$ is an ideal.
All algebras in the directed incidence family have these
properties, after ordering their four levels.

For $r\ge1$, let $\operatorname{Rep}_{r,B}(A)$ represent
unital $B$-algebra homomorphisms $A\to M_r(C)$ on
commutative $B$-algebras $C$.  Define its affine character
scheme by
\[
 \operatorname{Ch}_{r,B}(A)
 =\operatorname{Spec}\bigl(
 B[\operatorname{Rep}_{r,B}(A)]^{\mathrm{GL}_{r,B}}\bigr).
\]
The invariant ring here is the scheme-theoretic invariant
ring, retaining all coefficient nilpotents.

\begin{theorem}\label{thm:directed-classical-characters}
For every $r\ge1$, restriction to $S$ and inflation along
$A\to S$ induce mutually inverse isomorphisms
\begin{equation}\label{eq:directed-classical-character-comparison}
 \operatorname{Ch}_{r,B}(A)
 \simeq\operatorname{Ch}_{r,B}(S)
 \simeq
 \coprod_{\substack{\mathbf d=(d_1,\ldots,d_v)\in
                       \mathbb Z_{\ge0}^v\\
                     d_1+\cdots+d_v=r}}
                     \operatorname{Spec}B.
\end{equation}
These isomorphisms hold in every characteristic and after
every change of coefficient ring, including nonflat changes.
They identify direct sum with addition of rank vectors.
In particular the entire family of affine character schemes,
in all matrix sizes simultaneously, is fixed on every base
of the directed incidence construction.
\end{theorem}

\begin{proof}
Choose integers $w_1<\cdots<w_v$ and set
\[
 u(t)=\sum_i t^{w_i}e_i\in A\otimes_BB[t,t^{-1}].
\]
Conjugation by this unit fixes $S$ and multiplies $e_jAe_i$
by $t^{w_j-w_i}$.  Every strict corner therefore has strictly
positive weight.  The coordinate ring
$R=B[\operatorname{Rep}_{r,B}(A)]$ has the corresponding
nonnegative grading: coordinates of the universal matrices
for the $e_i$ have weight zero, and coordinates for a basis
of $e_jJe_i$ have weight $w_j-w_i$.  Every multiplication
and unit equation is homogeneous.  Its degree-zero ideal
consists exactly of the equations for the idempotents.
Consequently
\[
                 R_0=B[\operatorname{Rep}_{r,B}(S)].
\]
This identification is also split by setting all strict-corner
matrices equal to zero.

Let $f\in R^{\mathrm{GL}_{r,B}}$ and let
$\rho:A\to M_r(R)$ be the universal representation.
The conjugation-invariance identity remains true after
substituting the invertible matrix $\rho(u(t))$ for the
universal change of basis, over $R[t,t^{-1}]$.  This
substitution is precisely the preceding grading action.
Thus $f$ has weight zero.  Linear independence of the
Laurent monomials over $B$ proves this even when $B$ has
torsion or nilpotents.  Restriction and its split inflation
now give the exact equality
\[
       R^{\mathrm{GL}_{r,B}}
       =R_0^{\mathrm{GL}_{r,B}}.
\]
No averaging over $\mathrm{GL}_r$ is required.

A representation of $S=B^v$ is an ordered direct-sum
decomposition of the free rank-$r$ module.  Its locally
constant ranks give the finite set of vectors $\mathbf d$
in the statement.  On the component with ranks $\mathbf d$,
the change-of-basis group acts transitively in the fppf
topology, with stabilizer
$H_{\mathbf d}=\prod_i\mathrm{GL}_{d_i,B}$.
An invariant regular function pulls back to a left-invariant
function on $\mathrm{GL}_{r,B}$ and hence is constant;
faithfully flat descent gives exactly $B$ on that component.
Therefore the full invariant ring is the product of one
copy of $B$ for every rank vector.  All the displayed maps
use the same labelled idempotents after every base change,
and direct sum adds their ranks.  This proves every
assertion.
\end{proof}

\begin{remark}
The theorem concerns affine character schemes.  The full
representation schemes and their quotient stacks retain
extension data and stabilizers.  The directed algebras
carry no specified Hopf structure, so no tensor-product
operation on their representations is asserted.
\end{remark}

\section{The entire derived affine character schemes in characteristic zero}
\label{sec:directed-derived-characters}

Let $B$ now be a commutative $\mathbb Q$-algebra.  We use
cohomological DG algebras in nonpositive degrees.  The derived
representation scheme $\mathbf{Rep}_{r,B}(A)$ is the derived
functor of unital algebra maps to $M_r(-)$; a projectively
semifree associative resolution computes its commutative
coordinate DG algebra by replacing generators with their
universal matrices.  Its derived affine character scheme is
\[
 \mathbf{Ch}_{r,B}(A)
   =\operatorname{Spec}\bigl(
       \mathcal O(\mathbf{Rep}_{r,B}(A))^{\mathrm{GL}_{r,B}}\bigr).
\]
Here invariant functions are taken on the entire coordinate DG
algebra.  In characteristic zero the invariants functor is exact,
so this is also the derived affinization of the quotient stack.
The standard absolute and relative constructions and their
derived-fibre comparison are given in
\cite[Theorems~2.2, 2.3 and~2.6]{BerestKhachatryanRamadoss2013}.
The finite split model below gives the required relative version
over every coefficient $\mathbb Q$-algebra.

\begin{theorem}\label{thm:directed-derived-characters}
Let $A=S\oplus J$ be a directed finite free algebra as in
Section~\ref{sec:directed-affine-characters}, with
$S=B^v$ and all corners finite free.  For every $r\ge1$,
restriction and inflation give equivalences of derived affine
schemes
\[
 \mathbf{Ch}_{r,B}(A)
    \simeq\mathbf{Ch}_{r,B}(S)
    \simeq
 \coprod_{\substack{d_1+\cdots+d_v=r\\d_i\ge0}}
                         \operatorname{Spec}B.
\]
Thus the coordinate DG algebra is quasi-isomorphic to the
displayed product of copies of $B$, with no higher
representation-homology invariants.  The comparisons hold
on the whole relative family, commute with arbitrary changes
of coefficient $\mathbb Q$-algebras, and identify direct sum
with addition of rank vectors.  In particular they hold on
every characteristic-zero formal deformation in
Theorem~\ref{thm:smooth-proper-categorical-murphy}.
\end{theorem}

\begin{proof}
We first construct a complete resolution.  Write a generator
of the normalized $S$-relative bar--cobar resolution as
$[a_1|\cdots|a_n]$, for a tensor in $J^{\otimes_S n}$,
and place it in degree $1-n$.  Take the tensor algebra over
$S$ on every such generator, with differential
\begin{align*}
 d[a_1|\cdots|a_n]
  ={}&\sum_{i=1}^{n-1}(-1)^{i-1}
       [a_1|\cdots|a_ia_{i+1}|\cdots|a_n]\\
    &+\sum_{i=1}^{n-1}(-1)^i
       [a_1|\cdots|a_i]\,[a_{i+1}|\cdots|a_n].
\end{align*}
This is extended by the graded Leibniz rule; $S$ has zero
differential.  Associativity gives $d^2=0$, and the augmentation
sends $[a]$ to $a$ and every longer bar to zero.
There are no composable strict paths of length $v$, so the
construction is finite.  In the realizing four-level family
only $n=1,2,3$ occur.

Filter the resolution by the total underlying $J$-word length.
The merging part lowers this length, and the splitting part
preserves it.  At a fixed word of length $n>1$, the associated
graded differential is the cube complex indexed by the choices
of cuts in its $n-1$ gaps.  It is the tensor product of
$n-1$ two-term identity complexes and is split contractible.
The words of lengths zero and one leave precisely $S\oplus J$.
The finite filtration therefore proves that the augmentation
is a quasi-isomorphism over every $B$.  This proof is split
over $B$ and survives arbitrary base change.  Each generator
module is a finite projective $S$-bimodule, and its differential
uses only shorter generators.  Thus this is a projectively
semifree resolution in associative algebras under $S$.

Fix a rank vector $\mathbf d$ and the standard action of
$S$ on $B^r=\bigoplus_i B^{d_i}$.  For every bar generator
from vertex $i$ to vertex $j$, replace it with a full
$d_j\times d_i$ matrix of generators of degree $1-n$.
The displayed differential gives all their matrix coefficient
equations.  Let $C_{\mathbf d}$ be the resulting free
graded-commutative DG algebra.  It computes the entire
relative derived representation fibre.  Indeed the matrix
functor $M_r(-)$ preserves surjections and quasi-isomorphisms;
the representation adjunction applied to the preceding
projectively semifree resolution is therefore the derived
adjunction.  No coefficient equation or bar arity is omitted.

Let $H_{\mathbf d}=\prod_i\mathrm{GL}_{d_i,B}$ be the
block centralizer.  Its central cocharacter
$\lambda(t)=\operatorname{diag}(t^{w_i}I_{d_i})$,
with $w_1<\cdots<w_v$, acts on each generator matrix
from $i$ to $j$ with weight $w_j-w_i>0$.
Choose the corresponding pullback convention for the
coordinate action.  Every generator in every cohomological
degree has strictly positive weight, and the differential
preserves weight.  Consequently the weight-zero subalgebra
of $C_{\mathbf d}$ is exactly $B$, whence
\[
                   C_{\mathbf d}^{H_{\mathbf d}}=B
\]
as an equality of commutative DG algebras.
The block groups are linearly reductive over every
$\mathbb Q$-algebra: the rational Reynolds operator for
the split group over $\mathbb Q$ is $B$-linear after
extension of scalars.  Hence ordinary invariants compute
derived invariants and commute with the required coefficient
changes.  The strict weight-zero identity itself is already
an identity over the entire relative base.

It remains to remove the fixed idempotents.  An $S$-action
on the free module $C^r$ over a connective commutative DG
$B$-algebra $C$ is an ordered decomposition
$C^r\simeq\bigoplus_i P_i$ into finite projective
$C$-modules.  This is the exact product decomposition
of the module category of $S\otimes_B C=C^v$.
It retains homotopy-coherent actions as well as strict ones.
The rank-$\mathbf d$ decomposition functor is the
derived fibre of $\prod_i B\mathrm{GL}_{d_i}$ over
the trivial bundle in $B\mathrm{GL}_r$.  It is represented
by the ordinary smooth homogeneous scheme
$\mathrm{GL}_r/H_{\mathbf d}$.
Thus $\mathbf{Rep}_r(S)$ is precisely the ordinary
idempotent-decomposition scheme.  Equivalently, the separability
idempotent $\sum_i e_i\otimes e_i$ contracts all extra
idempotent coherences in a bar presentation.  This comparison
is integral and respects base change.

Restriction to $S$ now places the rank-$\mathbf d$
component of the full derived representation scheme over
$\mathrm{GL}_r/H_{\mathbf d}$, with relative fibre
$\operatorname{Spec}C_{\mathbf d}$ by the derived
representation adjunction.  Equivariant faithfully flat
descent identifies its quotient stack with
$[\operatorname{Spec}C_{\mathbf d}/H_{\mathbf d}]$.
Its derived invariant coordinate algebra is therefore
exactly $B$, as computed above.  Taking the finite disjoint
union over the rank vectors proves the theorem.

All resolutions, augmentations, sections and descent maps
come from the labelled corners and their full multiplication.
Their split construction commutes with every coefficient
change.  Block direct sum adds the idempotent ranks at the
level of the full derived representation functors, which
proves the final compatibility.
\end{proof}

The derived theorem concerns affine invariant functions.
The full framed derived representation scheme and the
quotient stack retain extension data.  The explicit commutative DG
model in this section uses characteristic zero.
Section~\ref{sec:integral-derived-characters} proves the entire
derived-global-functions comparison over every coefficient
ring by a simplicial model and derived Borel invariants.

\section{Derived affine characters over every coefficient ring}
\label{sec:integral-derived-characters}

Throughout this section $B$ is an arbitrary commutative ring.  We
use simplicial associative and simplicial commutative $B$-algebras.
In particular, no commutative DG model in positive characteristic
is implicit.  The derived representation scheme
$\mathbf{Rep}_{r,B}(A)$ represents the left derived functor of
unital algebra maps $A\longrightarrow M_r(-)$.  We define its
derived affine character algebra by
\[
 \mathcal C_{r,B}(A)
  =R\Gamma\bigl([\mathbf{Rep}_{r,B}(A)/\mathrm{GL}_{r,B}],
                   \mathcal O\bigr).
\]
Derived global sections retain the derived invariants.  They
can a priori have cohomology in either direction.  The result
below identifies their entire commutative derived algebra with
a discrete algebra.  In characteristic zero this definition
agrees with the invariant DG-algebra construction of
\cite[Section~2.3.5]{BerestKhachatryanRamadoss2013}.

\begin{theorem}\label{thm:integral-directed-derived-characters}
Let $A=S\oplus J$ be a finite free directed $B$-algebra, where
$S=\bigoplus_{i=1}^v Be_i\simeq B^v$, every corner is finite
free over $B$, and
\[
 e_iAe_i=Be_i,\qquad e_jJe_i=0\quad\hbox{unless }i<j.
\]
For every integer $r\geq1$, restriction to $S$ and inflation
along $A\longrightarrow S$ induce split equivalences, inverse
in the derived category, of commutative derived algebras
\[
 \mathcal C_{r,B}(A)\simeq\mathcal C_{r,B}(S)
   \simeq
 \prod_{\substack{d_1+\cdots+d_v=r\\d_i\geq0}}B.
\]
These comparisons commute with every change of coefficient
ring and with direct sums, which add the rank vectors.
The statement holds in every characteristic and over
nonreduced and mixed-characteristic rings.
\end{theorem}

We give the integral resolution and the derived invariant
calculation separately.  The second calculation also explains
why higher cohomology of non-linearly reductive groups does
not contribute in this particular representation problem.

\begin{lemma}\label{lem:integral-directed-simplicial-model}
Fix a rank vector $\mathbf d=(d_1,\ldots,d_v)$ with
$\sum d_i=r$.  The relative derived representation fibre over
the standard $S$-action on $B^r=\bigoplus_i B^{d_i}$ has a
model $\operatorname{Spec}C_{\mathbf d,\bullet}$ with the
following properties.  Each simplicial algebra
$C_{\mathbf d,n}$ is a polynomial $B$-algebra.  Its generators
are full matrices in strict corners $i\longrightarrow j$,
$i<j$.  Faces and degeneracies preserve these corner weights.
The construction and its augmentation commute with arbitrary
base change, and it computes the complete derived fibre.
\end{lemma}

\begin{proof}
Work first with augmented associative algebras under $S$.
Let $U$ take the augmentation ideal, viewed as an
$S$-bimodule, and let
\[
 F(V)=T_S(V)=S\oplus V\oplus V^{\otimes_S2}\oplus\cdots
\]
be its left adjoint.  The standard free simplicial resolution
is
\[
       P_n=(FU)^{n+1}(A),\qquad n\geq0.
\]
Its faces apply the counit at one position, and its
degeneracies insert the unit at one position.  The adjunction
identities give all simplicial identities.  After applying
$U$, insertion of the unit gives an extra degeneracy of the
augmented simplicial module.  It contracts the augmentation
onto $J$.  Thus $P_\bullet\longrightarrow A$ is a weak
equivalence, with a contraction on underlying augmented
modules that is defined over $B$ and survives every coefficient
change.  This is the standard resolution construction of
\cite[Section~14.34]{StacksProject}.

Choose a $B$-basis in every strict corner of $J$.  The
iterated tensor words in these bases give free generator
bases at every level.  A tensor word can have length at most
$v-1$, since its vertices strictly increase.  Each level is
therefore finite free over $B$.  Every generator remains in
a strict corner.  Degeneracies insert unary word levels;
they take basis words to basis words, and the degenerate
words form a subset of the generator basis.  The remaining
words give the nondegenerate simplicial generators.  The
free-map criterion for simplicial algebras
\cite[Chapter~II, Section~4]{Quillen1967} consequently makes
$P_\bullet$ a projectively cofibrant resolution under $S$.
Here a corner generator is a finite free module over the
corresponding factor of $S\otimes_BS^{\mathrm{op}}=B^{v^2}$,
hence a projective $S$-bimodule.  Its lifting property can
also be checked entry by entry in that corner.  No averaging
or division enters this argument.

After forgetting the augmentation, the same free-cell
resolution remains cofibrant in associative algebras under
$S$, by the identical generator argument.  Apply the
relative representation adjunction in this unaugmented
category to the entire resolution.  Its matrix-algebra
right adjoint is not required to have an augmentation to
$S$.  Replace each generator from $i$ to $j$ with a
full $d_j\times d_i$ matrix of commuting generators, and
apply every face and degeneracy to all its matrix entries.
This gives $C_{\mathbf d,\bullet}$.  The right adjoint sends
a simplicial commutative algebra $D$ to $M_r(D)$ with the
fixed standard $S$-action.  It preserves fibrations and weak
equivalences, since these are checked entry by entry on
underlying simplicial modules.  The adjunction therefore
computes its derived functor on $P_\bullet$.  This proves
the claimed derived-fibre assertion.

For completeness, this relative model also computes the
homotopy-coherent fixed-idempotent problem.  An $S\otimes_BD
=D^v$-action on a derived $D$-module is exactly its ordered
direct-sum decomposition into the $e_i$-summands.  With this
decomposition fixed, extending the action to $A$ is the
mapping problem for its corner algebra, with all composable
corner products.  The free resolution above resolves
precisely that problem.  Equivalently, the separability
element $\sum_i e_i\otimes e_i$ contracts the extra
idempotent coherences in an absolute bar presentation.
Thus fixing the strict idempotents has discarded no derived
directions.  This is an integral product decomposition of
module categories, rather than a characteristic-zero
strictification assertion.

All simplicial structure maps use the original full
multiplication of $A$.  Their formulas, generator bases and
contractions commute with $B\longrightarrow B'$.  Each
$C_{\mathbf d,n}$ is polynomial and hence $B$-flat; its
normalized simplicial module is a direct summand of a flat
module in each degree.  The resulting connective complex
is $K$-flat.  Accordingly the displayed coefficient change
also computes the derived coefficient change.
\end{proof}

\begin{lemma}\label{lem:integral-positive-block-invariants}
Let $H=\prod_i\mathrm{GL}_{d_i,B}$, and let $C_\bullet$ be
a simplicial commutative $B$-algebra with an $H$-action.
Suppose that a central cocharacter $\lambda:\mathbb G_m
\longrightarrow H$ makes every $C_n$ nonnegatively graded,
with weight-zero algebra exactly $B$, and that all simplicial
maps preserve this grading.  Then
\[
             R\Gamma([\operatorname{Spec}C_\bullet/H],
                      \mathcal O)\simeq B.
\]
This equivalence is induced by the structure map and
augmentation, and is preserved by arbitrary base change
whenever the given simplicial model is preserved by that
base change.
\end{lemma}

\begin{proof}
Let $P=T\ltimes U$ be the product of the standard Borel
subgroups of the factors of $H$, with split diagonal torus
$T$ and unipotent radical $U$.  The map
\[
 [\operatorname{Spec}C_\bullet/P]\longrightarrow
 [\operatorname{Spec}C_\bullet/H]
\]
is the associated full-flag bundle.  A full flag bundle is
a sequence of projective bundles.  At each projective-bundle
step $\pi$, the canonical map $\mathcal O\longrightarrow
R\pi_*\mathcal O$ is an equivalence, universally under base
change.  This follows from the usual affine-chart Cech
calculation for projective space, and therefore also holds
over a derived base.  Composition and faithfully flat
descent give the same conclusion for this flag bundle.
Consequently its two quotient stacks have the same derived
global-functions algebra.

Compute the latter algebra for $P=T\ltimes U$ by first
taking the $U$-cobar construction and then $T$-invariants.
Representations of the split torus are graded modules over
the character lattice, over every $B$.  Taking their
weight-zero summand is exact.  It also commutes with limits
in the category of graded modules, so it computes derived
$T$-invariants for the entire cobar totalization.  In
simplicial degree $n$ and normalized cobar degree $q$, the
underlying module is
\[
 C_n\otimes_B \overline{\mathcal O(U)}^{\otimes_Bq},
 \qquad
 \overline{\mathcal O(U)}=
           \ker(\mathcal O(U)\xrightarrow{\epsilon}B).
\]
This normalized cobar computes the full derived $U$-invariants:
the unnormalized terms are coinduced modules, and the usual
unit and counit supply the underlying split augmented
resolution.  Equivalently it is the faithfully flat
group-action nerve.  All terms and maps are $T$-equivariant.

Because $\lambda$ is central in $H$, its conjugation action
on $U$ is trivial.  Its weight-zero part in the displayed
term is therefore exactly
\[
                  B\otimes_B
                    \overline{\mathcal O(U)}^{\otimes_Bq}.
\]
Choose in each block of $T$ a strictly dominant or strictly
antidominant cocharacter, according to the convention for
the coordinate action.  Every root coordinate of
$\mathcal O(U)$ then has strictly positive weight.  This
statement is integral: $U$ is the upper unitriangular
matrix group and its coordinate ring is the polynomial
ring in its strict upper matrix entries.  Thus, for
$q>0$, every monomial of
$\overline{\mathcal O(U)}^{\otimes_Bq}$ has strictly
positive weight for this second cocharacter.  Its
$T$-invariants vanish.  When $q=0$ the invariants are
exactly $B$.

The entire normalized invariant model has consequently
become $B$ in cobar degree zero and the constant simplicial
degree, with zero in every other normalized degree.  There
is no boundedness or infinite-product interchange to check:
the invariant normalized terms themselves are zero in
positive cobar degree.  The structure map and augmentation
are multiplicative, so this proves the equivalence of
commutative derived algebras, not merely an isomorphism of
cohomology groups.  Torus weights are characters in an
integral lattice even in characteristic $p$; none of the
positive integers occurring as weights has been inverted.
All parts of the construction respect coefficient change.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral-directed-derived-characters}]
For a fixed rank vector, use the complete relative model
of Lemma~\ref{lem:integral-directed-simplicial-model}.
Its block centralizer is $H_{\mathbf d}=\prod_i
\mathrm{GL}_{d_i,B}$.  The cocharacter
\[
          \lambda(t)=\operatorname{diag}
                 (t^{w_1}I_{d_1},\ldots,t^{w_v}I_{d_v}),
           \qquad w_1<\cdots<w_v,
\]
makes every strict-corner matrix generator homogeneous of
positive weight $w_j-w_i$, after choosing the corresponding
coordinate-action convention.  With the inverse-pullback
convention on functions, use $\lambda^{-1}$ instead.
This holds for every
generator in every simplicial degree.  Its weight-zero
algebra is $B$.  Lemma~\ref{lem:integral-positive-block-invariants}
therefore computes the complete derived affine quotient
of this fibre as $\operatorname{Spec}B$.

It remains to remove the idempotent marking.  On a
connective simplicial commutative coefficient algebra $D$,
an $S$-action on $D^r$ is its ordered decomposition into
finite projective summands.  The product decomposition
$\operatorname{Mod}(D^v)=\prod_i\operatorname{Mod}(D)$
identifies the whole homotopy-coherent functor.  The
rank-$\mathbf d$ component is the derived fibre of
$\prod_iB\mathrm{GL}_{d_i}$ over the trivial object of
$B\mathrm{GL}_r$, represented by the ordinary smooth
homogeneous scheme $\mathrm{GL}_r/H_{\mathbf d}$.
Thus the full derived representation scheme restricts
over this component with the relative fibre just computed.
Equivariant faithfully flat descent identifies its full
quotient component with
$[\operatorname{Spec}C_{\mathbf d,\bullet}/H_{\mathbf d}]$.
The finite disjoint union over rank vectors gives the
asserted product algebra.

Restriction and inflation are split at the level of the
original algebras and of every displayed model.  The
comparisons consequently give the claimed split
equivalences.  The resolutions, flag-bundle comparison,
torus-weight projections and descent all commute with
coefficient change.  Block direct sum adds the ranks of
the idempotents throughout these constructions, proving
the final compatibility.
\end{proof}

\begin{corollary}\label{cor:arithmetic-universality-fixed-derived-characters}
In the directed families realizing arbitrary full
associative and smooth proper categorical deformation
singularities, every rank of derived affine characters is
constant over the whole coefficient scheme.  In particular,
the same statement holds along every obstructed equal-
characteristic path and every mixed-characteristic
deformation with prescribed arithmetic liftability.
It concerns derived global functions on the full
representation quotient stack; the framed derived
representation schemes and the quotient stacks themselves
can retain extension data.
\end{corollary}

\begin{proof}
Every algebra in the realizing family has its full directed
Peirce decomposition, free corners and the same diagonal
algebra $B^v$.  Apply the theorem to that relative algebra,
and then to its arbitrary coefficient changes.  The
comparison therefore holds on the actual nonreduced and
mixed-characteristic bases, including their full derived
invariant structure.
\end{proof}

\end{document}